\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=22mm,bottom=22mm,left=23mm,right=23mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{21,48,65}
\definecolor{sea}{RGB}{0,94,99}
\usepackage[bookmarksnumbered=true,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,pdfauthor={Yiran Lv},pdftitle={Sturmian spectra and the Gauss map}]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\head}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dH}{\dim_{\mathrm H}}

\newcommand{\id}{\mathbf 1}
\newcommand{\I}{\mathrm{I}}\newcommand{\II}{\mathrm{II}}\newcommand{\III}{\mathrm{III}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\begin{document}\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
\begin{center}
{\LARGE\bfseries\color{ink}Sturmian spectra and the Gauss map}\\[5pt]
{\large A direct proof for independent review}\\[4pt]
{\large\bfseries\color{ink}Yiran Lv}\\[4pt]
{\small\color{sea}Angular coordinates \enspace / \enspace Comparison of covers}
\end{center}
\noindent
For $\alpha=[0;a_1,a_2,\ldots]$ irrational, $V>0$ and $\omega\in\T$ let
\[
 (H_{\alpha,V,\omega}f)_j=f_{j-1}+f_{j+1}
   +V\id_{[1-\alpha,1)}(j\alpha+\omega\bmod 1) f_j .
\]
Write $\Sigma_{\alpha,V}$ for its spectrum, independent of $\omega$, and $G\alpha=\{1/\alpha\}$.

\begin{thm}\label{main}
For every $V>0$, the function $\alpha\mapsto\dH\Sigma_{\alpha,V}$ is Lebesgue almost everywhere constant.
\end{thm}

This is Bellissard's conjecture as stated in \cite[Conjecture 1.1]{DG} and \cite[Conjecture 1]{JL}. The proof retains the angular coding of the companion paper \emph{Statistical pressure for Sturmian spectra}. A determinant comparison gives distortion, and a direct comparison of covers replaces the pressure argument. Appendices B and C give stronger conclusions separately.

\section{A finite tree of intervals}\label{angles}
Use full traces as in \cite[Section 2.1]{JL}. Set
\[
 P_0=(2,E,E-V),\quad P_n=T_{a_n}P_{n-1},\quad
 T_a(x,y,z)=(y,h_a,h_{a+1}),
\]
where $h_0=x,\ h_1=z,\ h_{j+1}=yh_j-h_{j-1}$. Each $P_n$ satisfies
\begin{equation}\label{surface}
 x^2+y^2+z^2-xyz=4+V^2.
\end{equation}
The second coordinate $Y_n$ is monic of degree $q_n$, the convergent denominator, by induction on the degrees $(q_{n-1},q_n,q_n+q_{n-1})$, starting at $q_{-1}=0,q_0=1$. We use the periodic approximation
\begin{equation}\label{lim}
 K_n:=\{|Y_n|\le2\}\longrightarrow\Sigma_{\alpha,V}
 \quad\text{in Hausdorff distance},
\end{equation}
proved in Appendix~\ref{rat} to check the conventions.

For $|u|,|v|\le2$ put $R_\pm=uv/2\pm\sqrt{V^2+(4-u^2)(4-v^2)/4}$. Up to signs $(r,s,rs)$ with $r,s=\pm1$, use the following charts for the triple and the following digit transitions.
\begin{equation}\label{edges}
\begin{array}{c|c}
 \text{state}&(x,y,z)\\\hline
 \I&(u,R_+,v)\\
 \II&(R_+,v,vR_+-u)\\
 \III&(u,v,R_-)
\end{array}
\qquad
\begin{array}{c|c|c}
 \text{transition}&\#\text{ steps}& (q,\sigma)\\\hline
 \I\to\II&a-1&(2,+)\\
 \II\to\I,\III&1&(a+2,+),(a+1,+)\\
 \III\to\I,\III&1&(a+1,-),(a,-)
\end{array}
\end{equation}
Start in $\I$ or $\III$ with $u=2$ and $E=V+v$ or $E=v$, respectively. Each step $(q,\sigma)$ has labels $1\le l<q$, so $q=1$ gives no edge. The first row has just one choice, including the identity on the pair when $a=1$.

\head{One step}
Pass from $(u,v)$ to $(v,v')$ using $u=2\cos\phi$, $v=2\cos\theta$, $v'=2\cos\psi$ with angles in $[0,\pi]$. Define
\begin{equation}\label{phase}
 q\theta+\beta(\psi,\theta)+\sigma\beta(\phi,\theta)=l\pi,\qquad
 \beta(t,\theta)=\arcsin\frac{2\cos t\sin\theta}{\sqrt{V^2+4\sin^2\theta}} .
\end{equation}
For fixed neighbors there is a unique solution $\theta=f(\phi,\psi)\in(0,\pi)$ with
\begin{equation}\label{contraction}
 |f_\phi|,|f_\psi|\le\kappa/2,\qquad \kappa=2/\sqrt{V^2+4}<1 .
\end{equation}
Indeed
\[
 \beta_t=-\frac{2\sin t\sin\theta}{\sqrt{V^2+4\sin^2t\sin^2\theta}},\qquad
 \beta_\theta=\frac{V^2\cot\theta}{V^2+4\sin^2\theta}\tan\beta,\qquad
 |\beta_\theta|\le\frac{2V|\cos\theta|}{V^2+4\sin^2\theta}\le\tfrac12|\cot\theta|.
\]
At a root with $\theta\le\pi/q$ the signed sum of the two arcsines is nonnegative. So is the corresponding sum of tangents by oddness and monotonicity. Thus the central derivative $D$ of the left side of \eqref{phase} is at least $q$. Both signs reverse for $\theta\ge\pi-\pi/q$, again giving $D\ge q$. In between, $q\ge3$ and $D\ge q-\cot(\pi/q)\ge q(1-1/\pi)>2$. All roots cross upwards and the endpoint values bracket $l\pi$, proving uniqueness. Since $|\beta_t|\le\kappa$, implicit differentiation proves \eqref{contraction}.

\head{Verification of the code}
Set $U_0=u$, $U_1=R_\sigma(u,v)$, $U_{j+1}=vU_j-U_{j-1}$. The formula
\[
 U_j=\frac{\sigma\sqrt{V^2+4\sin^2\theta}}{\sin\theta}
       \sin(j\theta+\sigma\beta(\phi,\theta))
\]
holds at $j=0,1$ and satisfies the recurrence. Hence for $\epsilon=\sigma(-1)^{l+1}$,
\[
 \epsilon(U_{q-1},U_q,U_{q+1})=(R_+(v,v'),v',R_-(v,v')) .
\]
From $\III$ one has $h_j=U_j$, and from $\II$ one has $h_j=U_{j+1}$. This proves the last two rows of \eqref{edges}. From $\I$, each $(2,+)$ step replaces $(h_{j-1},h_j)$ by $(h_j,h_{j+1})$ while preserving $y=R_+(h_j,h_{j+1})$. After $a-1$ steps this gives chart $\II$. If the incoming signs are $(r,s,rs)$, the outgoing signs are $(s,\epsilon rs^a,\epsilon rs^{a+1})$ since $h_j$ picks up $rs^j$. Take $\epsilon=1$ in the first row. The signs start at $(1,1,1)$ and are fixed by the path even at zero coordinates.

For a finite path of $m$ steps fix $\theta_{-1}=0$ and $v_m=2\cos\theta_m\in[-2,2]$. The simultaneous equations $\theta_i=f_i(\theta_{i-1},\theta_{i+1})$, $0\le i<m$, contract the closed angle cube in the sup norm. The unique solution varies continuously in $v_m,V$. Its energy image is the band $B$, using $v_0=2\cos\theta_0$ at the root. Extensions give nested bands by uniqueness. Two terminal conditions change $\theta_i$ by at most $\pi\kappa^{m-i}$ by iterating \eqref{contraction} from the trivial bound $\pi$. Thus at digit level $n$
\begin{equation}\label{mesh}
 |B|\le2\pi\kappa^m,\qquad m\ge\lfloor n/2\rfloor ,
\end{equation}
since two zero-step transitions cannot be consecutive.

\section{Two geometric estimates}\label{cover}
\head{Distortion from a single cut}
Put $S_{ij}=\sqrt{V^2+4\sin^2\theta_i\sin^2\theta_j}$ and $w_{ij}=2\sin\theta_i\sin\theta_j/S_{ij}$. The Jacobian $L$ of the left sides of \eqref{phase} in the internal angles is tridiagonal with row
\[
 (-\sigma_i w_{i-1,i},\, D_i,\, -w_{i,i+1})
\]
omitting the exterior entries. Its diagonal is at least $2$ and the off-diagonal entries have modulus at most $\kappa$. The determinant is positive by scaling off-diagonal entries to zero. For $m\ge1$ the terminal variation gives the right side $w_{m-1,m}d\theta_m$ in the last row only. The cofactor for the first coordinate involves just the upper diagonal. Cramer's rule and cancellation of $\sin\theta_m$ give
\begin{equation}\label{derivative}
 \frac{d\theta_0}{d\theta_m}=\frac{\prod_{i<m}w_{i,i+1}}{\det L},\qquad
 \boxed{\frac{dE}{dv_m}=\frac1{\det L}
        \prod_{i<m}\frac{2\sin^2\theta_i}{S_{i,i+1}} .}
\end{equation}
Here $i$ starts at zero. Empty products and the empty determinant are one. The second formula extends continuously and positively to $v_m=\pm2$, giving the one-sided derivatives by the mean value theorem.

For two paths with a common segment of steps, renumber the segment $0,\ldots,h-1$. For $\Delta_i=|\theta_i-\widetilde\theta_i|$, \eqref{contraction} gives
\[
 (1-\kappa)\sum_{i<h}\Delta_i\le \tfrac\kappa2(\Delta_{-1}+\Delta_h)\le\kappa\pi.
\]
Also $|\partial_t\log\sin f|\le2/(VD)$ for either neighbor $t$ by the formula for $\beta_t$. The logarithms of the numerator products on the segment therefore differ by $O_V(1)$. The entries of the corresponding principal submatrices differ in total absolute sum by $O_V(1)$, since the derivatives of $D_i-q_i^{\rm step}$ and $w$ are bounded independently of the step integer $q_i^{\rm step}$.

For any two such matrices $A,B$ of equal size, $A_t=(1-t)A+tB$ has $\|A_t^{-1}\|_\infty\le(2-2\kappa)^{-1}$ by the equation at a largest coordinate. Hence
\begin{equation}\label{cut}
 |\log\det B-\log\det A|
 \le\int_0^1|\tr(A_t^{-1}(B-A))|\,dt
 \le\frac{\sum_{ij}|B_{ij}-A_{ij}|}{2-2\kappa}.
\end{equation}
The bound also applies when $B$ is obtained from $A$ by zeroing both off-diagonal entries across a cut. This splits the determinant into the product for the two segments at bounded logarithmic cost.

Consequently, for common labeled extensions $e$ of prefixes $p,p'$ ending in the same state,
\begin{equation}\label{relative}
 E'_p(v)\asymp_V |B_p|/4,\qquad
 |B_{pe}|/|B_p|\asymp_V |B_{p'e}|/|B_{p'}|.
\end{equation}
Indeed the first comparison follows from the whole-path estimate at two terminal values and integration. For $pe$ split \eqref{derivative} at the cut. By uniqueness the first block is exactly the prefix Jacobian with the cut angle as terminal value. Thus the prefix factor is comparable to $|B_p|/4$ and the remaining factor is comparable to that for $p'e$, uniformly in both terminal values. Integrate over $[-2,2]$. All constants are locally uniform in $V>0$.

\head{Multiplicity at one level}
Paths at level $n$ ending in $\II,\III$ give disjoint closed bands with union $K_n$. To see this, the counts transform at $a$ by
\[
 (A,B,C)\longmapsto ((a+1)B+aC,A,aB+(a-1)C).
\]
Starting from $(1,0,1)$ they are $(q_n,q_{n-1},q_n-q_{n-1})$. Each of the $q_n$ paths ending in $\II,\III$ satisfies $Y_n(E(v_m))=s v_m$ for a sign $s$ fixed by its labels. At any $t\in[-2,2]$ it therefore yields a simple root of $Y_n=t$ by \eqref{derivative}, including the endpoints.

For $V>4$ the root bands are disjoint. At the first split from a common prefix, a shared energy would give the same normalized parent and pair, since the inverse charts recover $(x,z),(xy-z,y),(x,y)$ respectively. Distinct targets require $y,h_a,h_{a+1}$ all in $[-2,2]$, impossible by \eqref{surface}, whose left side is at most $20$ there. For the same target, $q\theta+\sigma\beta(\phi,\theta)$ cannot lie within $\arctan(2/V)<\pi/2$ of two distinct label multiples of $\pi$.

For fixed $t$, coincidence of two labeled roots is a closed condition in $V>0$ by continuity and an open one by simplicity and local uniqueness. Hence there is no coincidence, and degree $q_n$ exhausts the roots. Two bands of this family meeting at $E$ would coincide in their root at $t=Y_n(E)$. Appending digit $1$ takes every $\I$ band unchanged to $\II$, so the $\I$ bands are disjoint among themselves as well.

Let $U_n$ be the union of all level-$n$ bands. Then $K_j\subset U_j\subset U_n$ for $j\ge n$. By \eqref{lim}, $\Sigma_{\alpha,V}\subset\bigcap_n U_n$. Conversely, finite branching gives a consistent infinite path for every point in the intersection. It visits $\II$ or $\III$ at least once in each pair of successive levels. The point belongs to infinitely many $K_j$ and hence to the spectrum by \eqref{lim}. Every finite path extends indefinitely, so each band contains a spectral point.

\section{Deleting a digit at typical frequencies}\label{delete}
For a prefix $p$ write $X_p$ for the energies of all its infinite continuations. Pair two prefixes $p,p'$ of equal terminal state with the same sequence of remaining digits $b_1,b_2,\ldots$. Matching continuations give a relation between $X_p$ and $X_{p'}$ projecting onto both sets. Energies may have several paths. By \eqref{relative},
\[
 |B_{p'e}|\le C_{p,p',V}|B_{pe}|
\]
for every extension $e$.

Let $J$ have length $r<\min(1,|B_p|)$. For every path extending $p$ and landing in $J$, stop at the first band of length $\le r$ after $p$. At each relative depth $k$ at most four parents of length $>r$ meet $J$, two per disjoint family. Each has at most $2b_{k+1}+1$ children. By \eqref{mesh}, for small $r$ every path stops by depth $N=\lceil C_V\log(1/r)\rceil$. Thus the entire related image of $J$ is covered by
\begin{equation}\label{cost}
 \text{at most }\ 4\sum_{k=0}^{N-1}(2b_{k+1}+1)
 \quad\text{intervals of length } C_{p,p',V}r .
\end{equation}
Suppose $\log(1+b_k)=o(k)$. The logarithm of the count in \eqref{cost} is at most $\log(8N)+\max_{j\le N}\log(1+b_j)=o(\log(1/r))$. For $t>s>\dH X_p$ every sufficiently fine cover of $X_p$ by intervals of positive lengths $r_i$ gives a cover of $X_{p'}$ with total $t$-cost bounded by
\[
 C^t\sum_i r_i^t r_i^{-(t-s)}=C^t\sum_i r_i^s .
\]
The right side can be arbitrarily small. Reversing the two prefixes gives equality of dimensions.

Use prefixes of depths three for $\alpha$ and two for $G\alpha$. Their remaining digits agree and every state occurs on both sides by the count formula. Pair each prefix with any prefix of the same terminal state on the other side. Taking finite unions gives
\[
 \dH\Sigma_{\alpha,V}=\dH\Sigma_{G\alpha,V}
 \quad\text{if }\log(1+a_n)=o(n).
\]

For fixed $V$ the spectrum depends continuously on the digit string in the Hausdorff metric, since equal prefixes give the same bands, each meeting both spectra, with mesh \eqref{mesh}. Hausdorff dimension is Borel on compact subsets of the line. Indeed vanishing of Hausdorff $s$-measure for rational $s>0$ is detected by finite covers by open intervals with rational endpoints of arbitrarily small mesh and total $s$-cost. Existence of each such cover is an open condition on the compact set.

The Gauss map preserves the ergodic probability $d\gamma=d\alpha/((1+\alpha)\log2)$, equivalent to Lebesgue measure. Since $\gamma(a_n\ge k)=\log(1+1/k)/\log2$, Borel--Cantelli gives $\log(1+a_n)=o(n)$ almost surely. Thus the measurable dimension function is invariant almost everywhere and so is almost everywhere constant. This proves Theorem~\ref{main}.\hfill$\square$

\appendix
\section{Periodic approximation}\label{rat}
Here we prove \eqref{lim} to avoid importing a spectral criterion with implicit conventions. For a comparison using bounded traces, see \cite[Theorem 2.1]{JL}.
Set
\[
 A_b=\begin{pmatrix}E-b&-1\\1&0\end{pmatrix},\quad
 M_{-1}=A_V A_0^{-1},\quad M_0=A_0,\quad M_n=M_{n-2}M_{n-1}^{a_n},
\]
so that Cayley--Hamilton gives $P_n=(\tr M_{n-1},\tr M_n,\tr(M_{n-1}M_n))$ and $M_1=A_V A_0^{a_1-1}$.
\begin{lem}\label{perlim}
The sets $K_n=\{E\in\R:|Y_n(E)|\le2\}$ converge in Hausdorff distance to the spectrum of $H_{\alpha,V,\omega}$ for every $\omega$.
\end{lem}
\begin{proof}
For $p/q$ in lowest terms write $C(p/q)$ for the letters $\lfloor(j+1)p/q\rfloor-\lfloor jp/q\rfloor$, $0\le j<q$. If $p/q<p'/q'$ and $qp'-pq'=1$, let $r=(p+p')/(q+q')$. Then
\begin{align*}
 jr-jp/q&=\frac{j}{q(q+q')}<\frac1q\qquad(0\le j\le q),\\
 (q+i)r-p-ip'/q'&=\frac{q'-i}{q'(q+q')}<\frac1{q'}\qquad(0\le i\le q').
\end{align*}
Thus in the first line the floors agree, and in the second they agree after subtracting $p$. Hence $C(r)=C(p/q)C(p'/q')$. For $n\ge2$ take the $a_n$ successive mediants of the $(n-2)$nd convergent with the fixed $(n-1)$st one. The two fractions remain adjacent with their order unchanged. Thus $C_n=C(p_n/q_n)$ is the concatenation of $C_{n-2}$ and $a_n$ copies of $C_{n-1}$, in one order or the other.

The transfer matrix of a word uses $A_{Vb}$ for letter $b$, with the first letter acting first. The initial words $C_0=0$ and $C_1=0^{a_1-1}1$ give $M_0,M_1$. If the two previous word matrices are $U,W$, the new trace and mixed trace are $\tr(UW^{a_n})$ and $\tr(UW^{a_n+1})$ in either order by cyclicity. Thus the trace triples equal $P_n$ by Cayley--Hamilton. By Floquet theory $K_n$ is the spectrum of the periodic repetition of $C_n$. Indeed a multiplier $e^{i\gamma}$ occurs exactly at $Y_n(E)=2\cos\gamma$, and Fourier decomposition in periods gives all the spectral values.

Fix a length $L$. For slope $\eta$ the word for phase $u\in[0,1)$ consists of differences of consecutive $\lfloor u+j\eta\rfloor$, $0\le j\le L$. For $\eta$ sufficiently close to $\alpha$ the initial floors and the order of the breakpoints $\{-j\eta\}$ are unchanged. They are distinct at $\alpha$. The words are constant on the resulting half-open intervals. An irrational orbit visits each one, and the rational phase-zero orbit at $p_n/q_n$ visits every left endpoint. Thus the two operators have precisely the same length-$L$ words for all sufficiently large $n$.

For each spectral energy of the irrational operator, a finitely supported unit vector with arbitrarily small residual can be translated to the periodic operator once $n$ is large. This gives one direction of convergence, uniformly by a finite net in the compact spectrum. Conversely, at any $E\in K_n$ translate a Bloch solution and its potential so that $|u_0|=\sup_j|u_j|=1$. For $\zeta_j=(1-|j|/L)_+$,
\[
 \|\zeta u\|_2\ge1,\qquad
 \|(H_{\rm per}-E)\zeta u\|_2\le 2\sqrt{2L+1}/L
\]
by subtracting the equation for $u$ and using $|\zeta_{j+1}-\zeta_j|\le1/L$. Copy the corresponding word of length $2L+1$ to the irrational potential. The residual gives the same uniform bound for the distance to its spectrum. Taking $L\to\infty$ proves the lemma.
\end{proof}

\section{Deleting a digit for every irrational frequency}\label{all}
There is a sharper version of \eqref{cost} which dispenses with all digit restrictions. We give the extra estimate because the number of children in one transition can be arbitrarily large.

Fix a nonforced parent $P$ and one target in \eqref{edges}. As the terminal angle $\theta$ of $P$ varies, its preceding angle $\phi(\theta)$ is $1$-Lipschitz. This follows from the same comparison as in \eqref{mesh}, with terminal difference $|\theta-\widetilde\theta|$ in place of $\pi$. In the empty case $\phi=0$. Set $B_*=\arctan(2/V)<\pi/2$. On the child with label $l$,
\[
 |F(\theta)-l\pi|\le B_*,\qquad
 F(\theta)=q\theta+\sigma\beta(\phi(\theta),\theta),\qquad
 |q\theta-l\pi|\le2B_* .
\]
The function $F$ is Lipschitz with constant at most $q+2/V+\kappa$. Hence at any two points in children with labels $l\ne j$ of this same target, writing $d=|l-j|$,
\[
 \frac{(\pi-2B_*)d}{q+2/V+\kappa}
 \le|\theta_l-\theta_j|\le\frac{(\pi+4B_*)d}{q}.
\]
The arithmetic mean of the two angles differs from $(l+j)\pi/(2q)$ by at most $2B_*/q$. The latter is at least $\pi/q$ from either endpoint. By \eqref{relative} and the exact difference of cosines,
\begin{equation}\label{pair}
 \frac{|E_l-E_j|}{|P|}
 \asymp_V
 \sin\frac{\theta_l+\theta_j}{2}\,
 \left|\sin\frac{\theta_l-\theta_j}{2}\right|
 \asymp_V\frac{d}{q}\sin\frac{(l+j)\pi}{2q}.
\end{equation}
The right side is independent of the prefix and of the positions within the two children.

At a fixed stopping parent in Section~\ref{delete}, group the stopped paths by target. If two paths in such a group use different labels, the distance of their related energies is at most $Cr$ by \eqref{pair}, since the corresponding parent lengths are comparable by \eqref{relative}. If they use the same label, their related energies lie in a single band of length at most $Cr$ by the same length comparison applied to the stopped child. This also handles a forced transition. Thus each group costs one interval. At most $8N$ intervals suffice in \eqref{cost}, irrespective of $b_k$. The same comparison of Hausdorff costs proves
\[
 \boxed{\dH\Sigma_{\alpha,V}=\dH\Sigma_{G\alpha,V}
      \quad\text{for every irrational }\alpha\text{ and every }V>0.}
\]
This controls covers of a relation. There is no assumption of a single-valued holonomy on overlapping charts.

\section{A common full set of frequencies}\label{joint}
Fix a compact interval $J\subset(0,\infty)$ of couplings. For the same path at $V,W\in J$ and the same terminal value, \eqref{contraction} gives
\[
 \max_{i<m}|\theta_i(V)-\theta_i(W)|\le C_J |V-W|
\]
by the fixed point equation, since $\partial_V\beta$ is bounded by $C_J\sin\theta$. The latter bound and $D\ge2$ give $|\partial_V\log\sin f|\le C_J$ at fixed neighbors. The two neighbor derivatives were bounded in Section~\ref{cover}. By \eqref{cut}, the log derivative in \eqref{derivative} therefore changes by at most $C_Jm|V-W|$. By \eqref{mesh} we have $m\le\log(2\pi/|B(V)|)/|\log\kappa(V)|$. Integrating the derivative ratio bound therefore gives, for $\delta=C'_J|V-W|<1/2$,
\[
 |B(W)|\le |B(V)|\exp(C_J m|V-W|)
             \le C''_J|B(V)|^{1-\delta}.
\]
Compare corresponding paths at the two parameters, starting at the same root in both trees. For one stopping parent $P$ of length $>r$ at $V$, the comparison \eqref{pair} across parameters gives for distinct labels of the same target
\[
 |E_l(W)-E_j(W)|\le C_J r\,\frac{|P(W)|}{|P(V)|}
                       \le C'_J r^{1-\delta}
\]
whenever the two source energies are in the testing interval. For equal labels use the bound on $|B(W)|$ for the stopped child. Thus a source interval of length $r$ costs $O_J(\log(1/r))$ intervals of size $O_J(r^{1-\delta})$. For each $t$ with $(1-\delta)t>\dH\Sigma_{\alpha,V}$ choose $s$ strictly between these two quantities. The total $t$-cost is bounded by a constant times the source $s$-cost since $r^{(1-\delta)t-s}\log(1/r)$ is bounded. Consequently
\[
 (1-\delta)\dH\Sigma_{\alpha,W}\le\dH\Sigma_{\alpha,V}.
\]
Reversing $V,W$ proves local Lipschitz continuity. Intersect the full sets of Theorem~\ref{main} for all positive rational couplings. The dimension functions of any two frequencies in this intersection agree on a dense set, hence on all of $(0,\infty)$.

\small
\head{AI disclosure}Yiran Lv directed the research. OpenAI Codex contributed substantially to the mathematical derivations and the writing. Human review has covered parts of the manuscript and remains incomplete. The proofs await independent verification, in particular the angular coding and the comparison of covers.

\end{document}